\documentclass[11pt]{article}
\usepackage[a4paper,margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{linkblue}{rgb}{0.09,0.25,0.43}
\usepackage[colorlinks,allcolors=linkblue,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\title{An Explicit Improvement on the Graybill--Deal Estimator\texorpdfstring{\\}{ }for All Sample Sizes}
\author{Adam Henriksson}
\date{14 November 2026}

\begin{document}
\maketitle
\begin{abstract}
For two independent normal samples with a common mean and unknown positive variances, we construct an unbiased convex combination of the sample means that has strictly smaller squared-error risk than Graybill--Deal at every parameter value. The construction works for every pair of sample sizes $m,n\ge2$, with constants that depend only on $m$ and $n$. We perturb the Graybill--Deal weight and show that the linear term in the risk change is negative. When one sample has size two, an additional correction keeps the quadratic term under control as the variance ratio approaches zero or infinity. This is a computer-assisted proof, with a formalization checked in Lean. The paper and formalization have not yet undergone independent review.
\end{abstract}

\section{Introduction}
Let $X_1,\ldots,X_m$ and $Y_1,\ldots,Y_n$ be independent samples from $N(\mu,\sigma_X^2)$ and $N(\mu,\sigma_Y^2)$, respectively. For $\theta=(\mu,\sigma_X^2,\sigma_Y^2)\in\mathbb R\times(0,\infty)^2$, write $R_\theta(\delta)=\mathbb E_\theta[(\delta-\mu)^2]$. The Graybill--Deal estimator \cite{graybill-deal} combines the sample means with weights proportional to $m/s_X^2$ and $n/s_Y^2$, where $s_X^2$ and $s_Y^2$ are the unbiased sample variances.

For equal sample sizes, Sinha and Mouqadem \cite{sinha-mouqadem} proved admissibility in a subclass of unbiased estimators and extended admissibility in a larger class. Pal and Lim \cite{pal-lim} established second-order admissibility and noted that general admissibility remained open. Pal et al.\ \cite{pal-et-al} compared Graybill--Deal with maximum likelihood and noted that admissibility was unresolved even in a class of unbiased location-scale equivariant estimators. When the sample sizes are equal, Duanmu, Roy and Schrittesser \cite[Corollary~5.3]{duanmu-roy-schrittesser} proved admissibility among convex combinations whose weights depend only on the sample variances. Elfessi and Pal \cite{elfessi-pal} studied the problem with known ordering of the population variances. Here both variances can take any positive values.

The squared difference of the sample means has long been used in the weights of common-mean estimators. Brown and Cohen \cite[Theorem~2.1]{brown-cohen} used it to improve on the first sample mean. Kubokawa \cite[Example~2.1]{kubokawa} discusses their estimator and related rules of Khatri and Shah \cite{khatri-shah}. Sinha and Mouqadem also considered a weight involving this squared difference, reproduced by Tiensuwan, Lertprapai and Sinha \cite[Section~3]{tiensuwan-et-al}. The comparison here is with Graybill--Deal under squared-error loss.

Matthews \cite{matthews} reported a machine-checked strict improvement for equal sample sizes $n\ge10$ and circulated a manuscript on the general two-sample case. Sanjay's release \cite{sanjay} reports a finite-risk estimator that strictly improves on Graybill--Deal for two or more normal samples, each of size at least two. Its stated result includes the two-sample cases considered here. The construction below gives a different explicit weight and proof. A differential identity determines the main correction, and a second correction handles sample size two.

\begin{theorem}\label{thm:main}
For each fixed pair of integers $m,n\ge2$, there is a measurable unbiased estimator of $\mu$ with finite squared-error risk strictly below that of the Graybill--Deal estimator at every $\theta\in\mathbb R\times(0,\infty)^2$. The improved estimator is a convex combination of the two sample means. Thus Graybill--Deal is inadmissible among all measurable estimators in this model.
\end{theorem}

\section{Risk decomposition}\label{sec:risk}

Let $p=m-1$, $q=n-1$, and $D=\overline{Y}-\overline{X}$. For the observed data, put
\[
 \begin{gathered}
 x=s_X^2/m,\qquad y=s_Y^2/n,\qquad z=D^2,\\
 S=x+y,\qquad W=x+y+z,\qquad h=x/S.
 \end{gathered}
\]
The Graybill--Deal estimator is $\delta_0=\overline{X}+hD$.
Put $V_X=\sigma_X^2/m$, $V_Y=\sigma_Y^2/n$, $V=V_X+V_Y$, and $w=V_X/V$. In the risk calculation below, $x,y,z$ denote the observed coordinates divided by $V$, and $S,W$ denote their corresponding sums. The weight $h$ is unchanged by this scaling, and we use corrections with the same invariance. Cochran's theorem \cite{cochran} gives the chi-square law of each scaled sample variance and its independence from the corresponding sample mean. The samples are independent, so $D$ is centered normal with variance $V$ and is independent of both sample variances. Thus the normalized coordinates are independent, with laws
\[
 \begin{gathered}
 x=(w/p)U_p,\qquad y=((1-w)/q)U_q,\qquad z=Z,\\
 U_p\sim\chi^2_p,\qquad U_q\sim\chi^2_q,\qquad Z\sim\chi^2_1.
 \end{gathered}
\]
The joint density is $K\rho e^{-r_x x-r_y y-r_z z}$, with $K>0$ chosen to make it integrate to one and
\[
 \rho=x^{p/2-1}y^{q/2-1}z^{-1/2},\qquad
 r_x=\frac{p}{2w},\qquad r_y=\frac{q}{2(1-w)},\qquad r_z=\frac12.
\]
For every variance ratio, these rates satisfy
\begin{equation}\label{eq:rates}
 \Lambda=r_x r_y-p r_z r_y-q r_z r_x=0,
 \qquad w=\frac{p r_y}{p r_y+q r_x}.
\end{equation}
We suppress the parameter subscript on risk and take expectations under the normalized law above.
\begin{lemma}[Risk decomposition]\label{lem:risk}
For any bounded measurable correction $a$ that depends only on the normalized coordinates and is homogeneous of degree zero, and any fixed $\epsilon\in\mathbb R$, the normalized risk change is
\begin{equation}\label{eq:risk}
 \begin{gathered}
 \frac{R(\overline{X}+D(h+\epsilon a))-R(\delta_0)}{V}
 =2\epsilon L(a)+\epsilon^2 Q(a),\\
 L(a)=\mathbb E[z(h-w)a],\qquad Q(a)=\mathbb E[za^2].
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
For a weight that depends only on the sample variances, see the risk formula of Sinha and Mouqadem \cite[Lemma~2.1]{sinha-mouqadem}. The argument below also allows dependence on $D^2$.

Put $E=\overline{X}-\mu+wD$, so the estimation error is $E+D(h-w+\epsilon a)$. Since $\operatorname{Cov}(E,D)=-V_X+wV=0$, joint normality makes $E$ independent of $D$, and the pair is independent of the sample variances. The cross term therefore has mean zero. Expanding the remaining square, dividing by $V$ and subtracting the risk at $\epsilon=0$ yields \eqref{eq:risk}. The estimator is unbiased because $E$ is centered and the second summand is odd in $D$ conditional on the sample variances. The bounded weight and finite second moments of the sample means give finite risk.
\end{proof}

\section{Constructing the correction}\label{sec:correction}

To decrease risk with a small positive $\epsilon$ in \eqref{eq:risk}, we look for $L(a)<0$. The identity for $w$ in \eqref{eq:rates} gives $h-w=(q r_x x-p r_y y)/(S(p r_y+q r_x))$. Writing $a=Sg/(z\rho)$ therefore turns $L(a)$ into a weighted Laplace integral of $g$. Multiplication by $q r_x x-p r_y y$ inside that integral is the same as applying $\mathcal J=-qr_x\partial_{r_x}+pr_y\partial_{r_y}$ to the transform.

The construction uses the rate equation $\Lambda=0$. By integration by parts, the operator $\mathcal B$ below multiplies a Laplace transform by $\Lambda$, while $\mathcal T$ acts on it as $\mathcal J$. A term with a factor $\Lambda$ can thus vanish at the model rates while its $\mathcal J$ derivative cancels an unwanted term. We apply this idea to a positive function $\psi$ that vanishes sufficiently fast at the coordinate faces.

For $x,y,z>0$, set
\[
 \begin{aligned}
 \psi&=\rho\frac{x^2y^2z^2}{W^4},\\
 \mathcal T f&=q\partial_x(xf)-p\partial_y(yf),\\
 \mathcal B f&=\partial_x\partial_y f-p\partial_z\partial_y f-q\partial_z\partial_x f.
 \end{aligned}
\]
\begin{equation}\label{eq:correction}
 g=\partial_z(\partial_x-\partial_y)\psi-\frac{1}{pq}\mathcal B(\mathcal T\psi),
 \qquad a_A=\frac{Sg}{z\rho}.
\end{equation}
We use $\delta_A=\overline{X}+D(h+\epsilon a_A)$ when both samples have at least three observations, with $\epsilon$ given in Section~\ref{sec:regular}. Set $a_A=0$ if any coordinate is zero and $h=1/2$ if $S=0$. These events have probability zero. The function $\psi$ has degree two more than $\rho$. The operator $\mathcal T$ preserves degree, while the mixed derivatives in $g$ lower it by two. Thus $g$ has the same degree as $\rho$ and $a_A$ is unchanged by scaling $x,y,z$ by the same positive factor.

The fractional powers in $\rho$ cancel upon differentiation and division in \eqref{eq:correction}, leaving a rational function that can be evaluated directly on the observations.

For $r=(r_x,r_y,r_z)\in(0,\infty)^3$, let $F(r)$ and $G(r)$ be the unnormalized Laplace transforms of $\psi$ and $g$ over the positive orthant. To compute $G$, integration by parts replaces each data derivative $\partial_i$ by multiplication by $r_i$. In the transform of $\mathcal T\psi$, the factor $x$ or $y$ becomes $-\partial_{r_x}$ or $-\partial_{r_y}$, respectively. The boundary terms are justified in Section~\ref{sec:bounds}. Substitution in \eqref{eq:correction} yields
\begin{equation}\label{eq:transform}
 G=r_z(r_x-r_y)F-\frac{\Lambda}{pq}\mathcal J F.
\end{equation}
Differentiate \eqref{eq:transform} before restricting the rates to $\Lambda=0$. At those rates,
\[
 \mathcal J\Lambda=pq r_z(r_x-r_y),\qquad
 \mathcal J G=-r_z(q r_x+p r_y)F.
\]
The first equality follows by expanding $\mathcal J\Lambda=(p-q)\Lambda+pq r_z(r_x-r_y)$. The derivative of the second term in \eqref{eq:transform} cancels $r_z(r_x-r_y)\mathcal J F$ from the first. The remaining term is negative because $F>0$. Returning to $L(a_A)$ through \eqref{eq:correction} and \eqref{eq:rates} gives the following identity.

\begin{lemma}[First variation]\label{lem:first}
For $p,q\ge1$,
\begin{equation}\label{eq:first}
 L(a_A)=\frac{K\mathcal J G}{p r_y+q r_x}=-K r_zF
 =-\frac12\mathbb E\left[\frac{x^2y^2z^2}{W^4}\right]<0.
\end{equation}
\end{lemma}

\section{Bounds for the differential correction}\label{sec:bounds}

Write $a_0=xy/W^2$ and set
\[
 C_0=(p+q+8)^2+5,\qquad C=C_0\left(1+\frac{6(p+q)(1+p+q)}{pq}\right).
\]
\begin{lemma}[Boundedness]\label{lem:bounded}
For $p,q\ge1$ and $x,y,z>0$,
\begin{equation}\label{eq:bounded}
 |a_A|\le C\frac{Sxy}{W^3}\le C a_0\le C h(1-h).
\end{equation}
\end{lemma}
\begin{proof}
For a monomial divided by $W^d$, with $d\ge0$ and numerator exponents $b_i\ge0$, its mixed derivative in distinct coordinates $x_i,x_j$ has absolute value at most the function times
\[
 \frac{(b_i+d)(b_j+d)+d}{x_i x_j}.
\]
Logarithmic differentiation gives this bound. For $\psi,x\psi/W,y\psi/W$, the quantity $(b_i+d)(b_j+d)+d$ is at most $C_0$. Also
\[
 \mathcal T\psi=2(q-p)\psi-4q x\psi/W+4p y\psi/W.
\]
The sum of the absolute coefficients is at most $6(p+q)$. In \eqref{eq:correction} this bounds $|g|$ by $C\psi(1/(xz)+1/(yz)+1/(xy))$. Substitution proves \eqref{eq:bounded}.
\end{proof}

For \eqref{eq:transform}, fix two positive coordinates and let the third tend to zero. Both $\psi$ and $\mathcal T\psi$, and their first derivatives in the other two coordinates, tend to zero. The numerator exponents are at least $3/2$, and the denominators stay positive. At infinity, the exponential factor makes the boundary terms vanish.

Since $\psi/(x_i x_j)\le\rho$ for distinct $i,j$, the mixed derivatives are bounded in absolute value by a constant times $\rho$. The corresponding bounds for the first derivatives and the functions themselves are constant multiples of $W\rho$ and $W^2\rho$. This gives absolute integrability for the successive integrations by parts. On a compact subset of the positive rate orthant, the integrands for $\mathcal JG$ and $\mathcal J^2F$ are bounded by a constant times $(1+W)^4\rho e^{-r_*W}$, where $r_*>0$ is a common lower bound on the rates. This function is integrable, so differentiation under the integral is valid.

\section{Domination when both samples have at least three observations}\label{sec:regular}

Define a positive constant depending only on $p,q$ by
\[
 c=\frac{\Pr(1\le U_p/p\le2)\Pr(1\le U_q/q\le2)\Pr(1\le Z\le2)}{512}.
\]
Write $d_k=1+2/k$.
\begin{lemma}[Moment bounds]\label{lem:moment}
For $p,q\ge1$,
\begin{equation}\label{eq:linear-bound}
 -L(a_A)\ge c w^2(1-w)^2.
\end{equation}
For $w\le1/2$ and $q>1$,
\begin{equation}\label{eq:inverse-moment}
 Q(a_0)\le \mathbb E[x^2/(y+z)]
 \le d_p w^2\frac{2q}{q-1}.
\end{equation}
\end{lemma}
\begin{proof}
On the event used to define $c$, we have $x\ge w$, $y\ge1-w$, $z\ge1$, and $W\le4$. Substitution in \eqref{eq:first} gives \eqref{eq:linear-bound}. The first inequality in \eqref{eq:inverse-moment} follows from $z y^2\le W^3$ and $W\ge y+z$. For the second, the rates of $y$ and $z$ are at most $q$. Use independent unit-rate gamma variables of shapes $q/2$ and $1/2$ to construct $y$ and $z$ by dividing by their respective rates. Dividing both variables by $q$ instead bounds their sum from below by a gamma variable of shape $(q+1)/2$ and rate $q$. Its reciprocal has mean $2q/(q-1)$. Since $x$ is independent of $y,z$ and $\mathbb E[x^2]=d_p w^2$, this gives the upper bound in \eqref{eq:inverse-moment}. Exchanging the samples gives the bound $d_q(1-w)^2\,\frac{2p}{p-1}$ for $w\ge1/2$ and $p>1$.
\end{proof}

For $p,q>1$, use \eqref{eq:bounded} and Lemma~\ref{lem:moment} on each half of the interval $0<w<1$ to obtain
\[
 Q(a_A)\le H(-L(a_A)),\qquad
 H=\frac{4C^2}{c}\max\left\{d_p\frac{2q}{q-1},\ d_q\frac{2p}{p-1}\right\}.
\]
Take $\epsilon=1/(1+C+H)$. Since $\epsilon C<1$, \eqref{eq:bounded} keeps the weight in $(0,1)$ when all three coordinates are positive. The specified boundary values lie in $[0,1]$. Since $\epsilon H<1$, the quadratic term in \eqref{eq:risk} is at most $-\epsilon L(a_A)$, and the sum is at most $\epsilon L(a_A)<0$. This establishes strict domination for every $m,n\ge3$.

\section{Domination when a sample has size two}\label{sec:two}

If $p=1$, the reciprocal moment used near $w=1$ in Section~\ref{sec:regular} is infinite. The same difficulty occurs near $w=0$ if $q=1$. The extra correction below gives a negative linear term of the same logarithmic order as the upper bound for the quadratic term on those tails. Its coefficient is kept small so the original correction controls the sign away from the endpoints.
\[
 a_B=\left(\mathbf 1_{\{x\ge3y\}}-\mathbf 1_{\{y\ge3x\}}\right)a_0,
 \qquad a_0=\frac{xy}{W^2}.
\]
When at least one sample has size two, use
\begin{equation}\label{eq:estimator-two}
 \delta_*=\overline{X}+D\{h+\epsilon(a_A+\eta a_B)\}.
\end{equation}
The constants $\epsilon,\eta>0$ depend only on $p,q$. Set $a_B=0$ when any coordinate vanishes, as for $a_A$. Both corrections have degree zero. Apply \eqref{eq:risk} with $a=a_A+\eta a_B$. We will use
\begin{equation}\label{eq:bounds-two}
 |a_A|\le C a_0,\qquad |a_B|\le a_0\le h(1-h),\qquad
 -L(a_A)\ge c w^2(1-w)^2>0.
\end{equation}

\subsection{The endpoint bound for a sample of size two}

\begin{lemma}[Size-two endpoint]\label{lem:critical}
Suppose $p=1$ and $1/2\le w<1$. Put $u=1-w$ and $U=U_q/q$. Define $b_q=\Pr(1\le U\le2)/(96\pi e)$ and
\[
 \tau_q=\exp\bigl[-2\{1+\log24+(d_q+1/4)/b_q\}\bigr].
\]
Then
\begin{equation}\label{eq:quadratic-tail}
 Q(a_0)\le (4d_q+1)u^2(1+\log(1/u)).
\end{equation}
For $0<u\le\tau_q$, we also have
\begin{equation}\label{eq:linear-tail}
 L(a_B)\le -(b_q/2)u^2\log(1/u).
\end{equation}
For $q=1$ and $0<w\le1/2$, exchange the samples, using $u=w$ and $p$ in place of $q$.
\end{lemma}
\begin{proof}
Write $y=uU$ and let $A=x+z$. The variables $x,z$ have gamma shape $1/2$ and rates in $[1/2,1]$. In the convolution for the density of $A$ at $r>0$, the exponential is at most $e^{-r/2}$ and $\int_0^r[x(r-x)]^{-1/2}\,dx=\pi$. With the coefficient $\sqrt{r_xr_z}/\pi$, the density is therefore at most $e^{-r/2}$. Since $zx^2\le W^3$,
\[
 Q(a_0)\le\mathbb E[y^2/(A+y)].
\]
For fixed $y>0$, split the integral at $r=1$. On $(0,1)$ use the density bound by $1$, and on $(1,\infty)$ bound the integrand by $e^{-r/2}$. Thus
\[
 \mathbb E[1/(A+y)\mid y]\le \log(1+1/y)+2.
\]
For $y=uU$ with $0<u\le1/2$, use
\[
 \log(1+1/(uU))\le 1+\log(1/u)+\log^+(1/U).
\]
Here $\log^+t=\max\{\log t,0\}$. For $U\ge1$, use $1+1/(uU)\le 1+1/u$. For $U<1$, use $1+1/(uU)\le (1+1/u)/U$. Since $\mathbb E[U^2]=d_q$ and $U^2\log^+(1/U)\le1$, the last two inequalities give $Q(a_0)\le u^2\{(3+\log(1/u))d_q+1\}$, which implies \eqref{eq:quadratic-tail}.

To estimate $L(a_B)$, first take the contribution on $x\ge3y$. From $h-w=(ux-wy)/S$, the term from $ux$ is at most $u\mathbb E[y]/4=u^2/4$, using $x/S\le1$ and $zx/W^2\le1/4$. The term from $-wy$ has magnitude
\[
 w\mathbb E\left[y^2\frac{zx}{SW^2}\mathbf 1_{\{x\ge3y\}}\right].
\]
Restrict to $U\in[1,2]$, $A\in[24u,1]$, and $x/A\in[1/3,2/3]$. There $x\ge3y$, $y\ge u$, $z\ge A/3$, $x/S\ge3/4$, and $W\le2A$. Thus $zx/(SW^2)\ge1/(16A)$. Under the change $(x,z)=(r v,r(1-v))$, the joint density of $(A,x/A)$ is at least $1/(\pi e)$ throughout the displayed $r,v$ region. This follows from the exact density
\[
 \frac{\sqrt{r_x r_z}}{\pi\sqrt{v(1-v)}}
 \exp[-r(r_xv+r_z(1-v))],
\]
using $r_x,r_z\in[1/2,1]$ and $r\le1$. Integrating $1/r$ from $24u$ to $1$, using the interval of length $1/3$ for $v$ and $w\ge1/2$, bounds the magnitude below by
\[
 b_q u^2\log(1/(24u)),\qquad 0<u<1/24.
\]

On $x\le y/3$, the absolute contribution to $L(a_B)$ is at most $\mathbb E[z a_0\mathbf 1_{\{x\le y/3\}}]$. For fixed $x,y$, drop the exponential from the chi-square density of $z$ and integrate $z/W^2$. The result is $\sqrt{\pi/8}/\sqrt S\le1/\sqrt S$. Since $S\ge y$, the remaining integrand is bounded by $x\sqrt y\,\mathbf 1_{\{x\le y/3\}}$. The density of $x$ is bounded by $x^{-1/2}$, and $\int_0^{y/3}x^{1/2}\,dx\le y^{3/2}$. Thus this contribution is at most $\mathbb E[y^2]=d_q u^2$. Combining the bounds gives
\[
 L(a_B)\le u^2\{d_q+1/4-b_q\log(1/(24u))\}.
\]
The cutoff $\tau_q$ is less than $1/24$. If $0<u\le\tau_q$, write $\ell_u=\log(1/u)$. The definition of $\tau_q$ gives $\ell_u\ge2(1+\log24+(d_q+1/4)/b_q)$. Using $\log(1/(24u))=\ell_u-\log24$ in the last display then proves \eqref{eq:linear-tail}.

Exchanging the samples changes the signs of $a_B$ and $h-w$ and leaves their product unchanged. Thus for $q=1$ the bounds at $w\downarrow0$ use $u=w$ and $p$ in place of $q$. When $m=n=2$, both endpoints are of this type.
\end{proof}

\subsection{A single choice of constants for all variance ratios}

Call an endpoint critical when the sample whose mean has the larger variance has size two. Thus the endpoint $w\uparrow1$ is critical if $p=1$, and $w\downarrow0$ is critical if $q=1$. At any other endpoint, write $k>1$ for the degrees of freedom of the sample whose mean has the larger variance, $\ell$ for those of the other sample, and set $u=\min\{w,1-w\}$. By \eqref{eq:inverse-moment} and its exchanged version, $Q(a_0)\le B_{k,\ell}u^2$ with $B_{k,\ell}=2k d_\ell/(k-1)$. In the notation of the endpoint $w\uparrow1$, $|h-w|\le u+y/S$ and $z a_0\le y/4$. Also $(y/S)z a_0\le y^2/(x+z)$. Applying the inverse-moment bound in \eqref{eq:inverse-moment} gives
\begin{equation}\label{eq:other-tail}
 |L(a_B)|\le (1/4+B_{k,\ell})u^2.
\end{equation}
The same argument applies after exchanging the samples. For all $0<w<1$, we also have $|L(a_B)|\le1/4$ and $Q(a_0)\le1/16$, since $a_0\le1/4$ and $\mathbb E z=1$.

To choose $\eta$, let $\tau$ be the minimum of $1/4$ and the cutoffs $\tau_\ell$ from Lemma~\ref{lem:critical} for the critical endpoints of the given pair of sample sizes. Here $\ell$ is the number of degrees of freedom of the other sample. Let $M$ be the maximum of $1/(c\tau^2)$ and the values $4(1/4+B_{k,\ell})/c$ for the noncritical endpoints. Then $\max(L(a_B),0)\le M(-L(a_A))$ for every $w$. On a critical tail this follows from \eqref{eq:linear-tail}. On a noncritical tail it follows from \eqref{eq:other-tail} and \eqref{eq:bounds-two}. On $[\tau,1-\tau]$, \eqref{eq:bounds-two} gives $-L(a_A)\ge c\tau^2/4$. Taking $\eta=1/(1+2M)$ gives
\[
 L_*=L(a_A+\eta a_B)\le L(a_A)/2<0.
\]
On each critical tail \eqref{eq:linear-tail} also gives $-L_*\ge (\eta b_\ell/2)u^2\log(1/u)$.

By \eqref{eq:bounds-two}, $Q(a_A+\eta a_B)\le(C+\eta)^2Q(a_0)$. We bound $Q(a_0)/(-L_*)$ in each of the three regions.
\begin{itemize}
\item On $[\tau,1-\tau]$, $Q(a_0)\le1/16$ and $-L_*\ge c\tau^2/8$, which give $1/(2c\tau^2)$.
\item On a noncritical tail, $Q(a_0)\le B_{k,\ell}u^2$ and $-L_*\ge c u^2/8$, which give $8B_{k,\ell}/c$.
\item On a critical tail, \eqref{eq:quadratic-tail} and \eqref{eq:linear-tail} with $\log(1/u)\ge1$ give $4(4d_\ell+1)/(\eta b_\ell)$.
\end{itemize}
Let $H_*$ be $(C+\eta)^2$ times the maximum of the bounds that apply to the pair of sample sizes. Then $Q(a_A+\eta a_B)\le H_*(-L_*)$ for every $0<w<1$.

Choose $\epsilon=1/(1+C+\eta+H_*)$. Since $\epsilon(C+\eta)<1$, \eqref{eq:bounds-two} keeps the weight in $(0,1)$ on the positive orthant, with boundary values in $[0,1]$. Since $\epsilon H_*<1$, the quadratic term in \eqref{eq:risk} is at most $-\epsilon L_*$, giving a normalized risk change of at most $\epsilon L_*<0$. The correction is bounded and even in $D$, so Lemma~\ref{lem:risk} gives unbiasedness and finite risk. This proves Theorem~\ref{thm:main} in the remaining cases.

\section{Size of the correction}\label{sec:scale}
The choices above give $\epsilon\approx2.5\times10^{-14}$ at $(m,n)=(3,3)$ and $\log_{10}\epsilon\approx-28951.5$ at $(2,2)$. In the latter case, both $\epsilon$ and $\eta$ are below the range of double precision. The improvement certified by these constants is of theoretical interest. At a fixed variance ratio, the Graybill--Deal risk also tends to zero as both variances tend to zero, so no dominating rule in this model can reduce risk by a fixed positive amount throughout the parameter space.

The same risk bounds apply for real $p,q\ge1$ in a related experiment. Take two independent normal observations with common mean $\mu$ and variances $V_X,V_Y$, and two independent variance observations with laws $V_X U_p/p$ and $V_Y U_q/q$, independent of the normal observations. This experiment has the same normalized laws used in Section~\ref{sec:risk}, with chi-square laws for real degrees of freedom.

\paragraph{Use of AI tools.}
The research, the programs and a draft of this paper were developed
with the assistance of AI models. The main AI contributions to the proof came from
GPT-6.1 Sol and GPT-6 Astra. The author is responsible for the content.

\paragraph{Code availability.}
The \href{https://zenodo.org/records/24232282/files/Graybill_Deal_v2_proof_and_verification.zip?download=1}{verification archive} contains the LaTeX source, scripts and instructions for reproducing the symbolic and numerical checks. The \href{https://zenodo.org/records/24232282/files/Graybill_Deal_Lean_Complete_v2.zip?download=1}{Lean archive} uses Lean~4 \cite{lean4} and mathlib \cite{mathlib}. Its theorem \texttt{GraybillDeal.graybillDeal\_inadmissible} proves Theorem~\ref{thm:main} from the normal sampling model. Both archives are available on \href{https://zenodo.org/records/24232282}{Zenodo}.

\clearpage
\begingroup
\raggedright

\endgroup
\makeatletter
\def\ps@contact{%
  \let\@oddhead\@empty
  \let\@evenhead\@empty
  \def\@oddfoot{\hfil\thepage\hfil\llap{\fontsize{7}{8.4}\selectfont
    \href{mailto:adam@airxiv.io}{adam@\textbf{airxiv.io}}}}%
  \let\@evenfoot\@oddfoot}
\makeatother
\thispagestyle{contact}
\end{document}